\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs,needspace}
\usepackage[letterpaper,textwidth=6.2in,textheight=9in,centering]{geometry}
\usepackage[expansion=false]{microtype}

\usepackage{xcolor,tikz,listings}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing}
\usepackage{xurl}
\definecolor{ink}{HTML}{16394C}
\definecolor{ocean}{HTML}{036B76}
\definecolor{rust}{HTML}{983E1E}
\definecolor{slate}{HTML}{495766}
\usepackage[pdfencoding=auto,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ocean]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Ce Shen},pdftitle={A Complete Binary Test for Window Rewrites in lean-stablehlo},
  pdfkeywords={Lean 4, StableHLO, translation validation, tensor compilers, conformance testing}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\code}[1]{{\small\ttfamily\detokenize{#1}}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\githome}{https://github.com/shencebebetterme}
\tikzset{box/.style={draw=ink,rounded corners=1pt,fill=ink!3,align=center,
  inner sep=5pt,font=\small},arr/.style={-{Stealth[length=4.4pt]},semithick,ink}}
\makeatletter
\renewcommand{\@settitle}{%
  \begin{center}\Large\bfseries\@title\par\end{center}}
\renewcommand{\@setauthors}{%
  \begingroup\centering\normalfont
  \vskip 1em
  {\small\scshape\authors\par}\vskip .35em
  \footnotesize
  \def\address##1##2{##2\par}%
  \def\email##1##2{\href{mailto:##2}{\texttt{##2}}\par}%
  \addresses
  \endgroup
  \global\let\addresses\@empty}
\makeatother
\title[Window rewrites in lean-stablehlo]{A Complete Binary Test for Window Rewrites\\in \texttt{lean-stablehlo}}
\author{Ce Shen}
\address{Beijing Institute of Mathematical Sciences and Applications (BIMSA)\\
Huairou District, Beijing 101408, China}
\email{shence@bimsa.cn}
\date{December 30, 2026}
\newcommand{\win}[1]{\href{\githome/lean-stablehlo/blob/bb7537cd7a202622318a24384e9e1bae26f6a6e4/StableHLO/Window.lean}{\code{#1}}}
\newcommand{\lib}[2]{\href{\githome/lean-stablehlo/blob/bb7537cd7a202622318a24384e9e1bae26f6a6e4/StableHLO/#1.lean}{\code{#2}}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\run}{\operatorname{run}}
\newcommand{\obs}{\operatorname{obs}}
\newcommand{\flag}{\mathbf{1}}
\newcommand{\zz}{\mathbf 0}
\begin{document}
\begin{abstract}
A tensor program writes a rectangular patch and reads a window of
the updated cache. Its transposed deployment may remove any of four
corrections for negative indices. We construct one input pair over
$\{0,1\}$ and one tuple of starts, shared by all sixteen deployments.
Comparing just the write corner of the cache and the first cell of
the read window decides equivalence for every payload and every
start in a product of signed intervals. We prove this result in
Lean 4 by extending the \texttt{lean-stablehlo} library. The key step
is to label the updated cache so that both observations can distinguish
all relevant changes at once. Neither output can be discarded in
general. If both origins may move arbitrarily, three symbols always
suffice. Four geometric checks decide when a third symbol is necessary.
Each check can be the only one to detect the obstruction. We give a direct labeling rule when
two suffice and three competing placements otherwise. In a CPU
experiment on 21 profiles, the binary test separates all 233 invalid
profile and policy pairs from 103 valid ones. Comparing origins at
all combinations of interval endpoints detects 29 of the 233.
\end{abstract}
\maketitle

\section{Introduction}

Consider a $4\times5$ array, a $3\times3$ update and a $3\times2$
read. The intended write starts at row $-1$. A source front end
adds the height, yielding $3$, and the window operation shifts the
start back to $1$ so the update fits. A candidate rewrite drops the
addition and clamps to $0$. On a concrete pair of inputs, all
twenty cache words and six read words agree between the two
programs. Yet twelve cache words and all six read words have
different origins. Both executions are reproducible on the CPU.
Section~\ref{sec:experiment} gives the exact arrays.

This is a translation validation problem~\cite{tv}. The candidate
is an intentionally faulty specialization. Both the interpreter and
the compiler can implement it correctly and still disagree with the
source. The task is to validate the transformation under a promised
range of dynamic starts. A check on a successful example leaves
two questions open. Could different data distinguish the programs?
Could another allowed start expose a difference?

We present the window interface of
\href{\githome/lean-stablehlo/tree/bb7537cd7a202622318a24384e9e1bae26f6a6e4}{\texttt{lean-stablehlo}},
a Lean~\cite{lean} library for reasoning about tensor operations and their
lowerings. It addresses both questions.
At a fixed start and cell, tagging the two inputs with distinct
coordinates makes a single comparison complete for all payloads.
A separate arithmetic theorem computes the least set of sign tests
needed over the deployment intervals. The latter theorem is an
especially inexpensive way to decide the modeled problem. But a
user who can also evaluate the transformed graph may want a concrete
test with the same discriminating power, even when the element type
has few values. Enumerating all coordinates as distinct labels is
then expensive or impossible. The optimum sign policy also gives
no immediate recipe for choosing data that expose every incorrect
policy at the same locations.

Our main result is that \emph{one shared binary test suffices}.
The test inspects two fixed output locations. Its starts, arrays
and locations depend only on extents and promised intervals. The
choice of replacement policy is immaterial to the construction.
The proof proceeds in three steps.
\begin{enumerate}
\item A single admitted tuple simultaneously activates every
correction that can affect any start in the product.
\item We realize a chosen image of the updated cache with one
overwritten input cell set aside as a marker.
\item We show that all constraints on this image from the write
observation and all constraints from the read observation meet in
at most one relevant position. Choosing the polarity of the read
labels resolves that overlap.
\end{enumerate}
We give matching limits for the number of observed ports and, for
unrestricted replacement starts, the size of the alphabet. The
second result has an exact refinement. For a fixed call and
arbitrary replacement origins, the obstruction to a binary test
can be decided from four small displacements. Its proof reduces
simultaneous detection to a directed graph of input tags. The
resulting construction assigns each input bit independently, without
building this graph.
The completeness claim applies to a specific family of graphs. A
successful test on unknown code alone cannot establish that the code
belongs to this family.

\section{The model and the existing library}\label{sec:model}
\subsection{Two output ports}
A point is a pair of natural numbers in row, column order. For
an extent $N$ let $[N]$ denote the set of points $i$ with
$0\leq i_j<N_j$ in each component. Write $P$ for the patch extent
and $V$ for the view extent, and assume
$0<P_j,V_j\leq N_j$. Operands $X,Y$ have shapes $N,P$.
For a legal write origin $u$ and read origin $r$, define
\begin{equation}\label{eq:run}
  Z_u(i)=
  \begin{cases}
       Y(i-u)&i\in u+[P],\\
       X(i)&\text{otherwise},
  \end{cases}
  \qquad
  \run(u,r;X,Y)=\bigl(Z_u,\ j\mapsto Z_u(r+j)\bigr).
\end{equation}
The first port exposes $[N]$ and the second $[V]$. In Lean
a plane is a total function on points, and observations require
an in-bounds proof. This arrangement removes partial accesses from
the algebra of transposition. The theorem \win{Plan.in_bounds}
separately proves that every exposed reference value originates
in an actual input cell.

The target transposes both operands, uses column, row order for
the update and the read, then transposes both outputs back.
The identity \win{Plan.cancel_transposes} reduces its semantics to
\eqref{eq:run} with possibly different origins $w,t$. Component
exchange preserves rectangular membership and commutes with
coordinate addition and with subtraction on the covered region.

\subsection{Two layers of index adjustment}
The two StableHLO primitives share the same clamping rule~\cite{hlo}.
For \code{dynamic_update_slice} and \code{dynamic_slice}, consider
an axis of extent $n$ with a window of width $d$. Define
\[
  c_{n,d}(i)=\min\{n-d,\max\{0,i\}\},\qquad
  s_n(i)=
  \begin{cases}i+n&i<0,\\i&i\geq0.\end{cases}
\]
The source uses $c_{n,d}(s_n(i))$. The sign adjustment is in the
JAX lowering~\cite{jax}. StableHLO itself performs the clamp.
A policy bit $b$ keeps the adjustment for $b=1$ and uses
$c_{n,d}(i)$ for $b=0$. In the latter case the target floors the
argument at zero before calling the no-negative-indices primitive.
For $n<2^{31}$ and signed 32-bit starts, \win{signed32_exact} proves
that the selected value agrees with the integer expression $s_n$.
An addition in the discarded branch may wrap. For the negative
branch the selected sum is representable. Input bounds and the
front end that constructed these operations still matter.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\begin{scope}[x=.79cm,y=.79cm]
\fill[ink!4] (0,0) rectangle (5,4);
\fill[ocean!16] (2,0) rectangle (5,3);
\draw[step=1,slate!65,thin] (0,0) grid (5,4);
\draw[ocean,thick] (2,0) rectangle (5,3);
\draw[rust,very thick,dashed] (3.05,.05) rectangle (4.95,2.95);
\node[ink] at (2.5,4.52) {Source};
\node at (2.5,2.5) {\color{ocean}$u$};
\node at (3.5,2.5) {\color{rust}$r$};
\node at (2.5,-.48) {$u=(1,2)$};
\end{scope}
\begin{scope}[xshift=7cm,x=.79cm,y=.79cm]
\fill[ink!4] (0,0) rectangle (5,4);
\fill[ocean!16] (2,1) rectangle (5,4);
\draw[step=1,slate!65,thin] (0,0) grid (5,4);
\draw[ocean,thick] (2,1) rectangle (5,4);
\draw[rust,very thick,dashed] (3.05,.05) rectangle (4.95,2.95);
\node[ink] at (2.5,4.52) {Omitted row correction};
\node at (2.5,3.5) {\color{ocean}$w$};
\node at (3.5,2.5) {\color{rust}$t$};
\node at (2.5,-.48) {$w=(0,2)$};
\end{scope}
\draw[arr] (4.3,1.7)--(6.65,1.7) node[midway,above,font=\footnotesize]{drop add};
\end{tikzpicture}
\caption{Rows increase downwards. The solid rectangle is the write.
The dashed read remains at $r=t=(1,3)$, but the patch cells it reads
change. In this picture the start tuple is $(-1,7,1,-1)$.}
\label{fig:shift}
\end{figure}

\subsection{The policy theorem}
There are four axes in the order write row, write column, read row,
read column. Each raw start $i_a$ ranges independently over a
nonempty closed integer interval $[l_a,h_a]$. A plan $p$ records
extents and intervals. Specializing the plan by a mask
$m\in\{0,1\}^4$ chooses the retained corrections. Define
$\mathcal E(p,m)$ by equality of both ports at all in-bounds
coordinates, for every admitted tuple and every pair of payloads
over every element type. This is the library's \win{Plan.Equivalent}
applied to \code{p.specialize m}.

\begin{proposition}[Library policy criterion]\label{prop:policy}
Define $B_a$ for an axis with extent $n$ and window width $d$ by
\begin{equation}\label{eq:need}
      B_a\quad\Longleftrightarrow\quad
            d<n\ \land\ l_a<0\ \land\ -n<h_a .
\end{equation}
Then $\mathcal E(p,m)$ holds if and only if $B_a$ implies $m_a=1$
on every axis.
\end{proposition}
\begin{proof}
For a proper window the two starts differ exactly on $-n<i<0$.
A full window always starts at zero. For positive widths the interval
meets this open range for a proper window exactly under
\eqref{eq:need}. This gives sufficiency. To see necessity, tag
patch cells by their offsets and original cells by a disjoint
sentinel. Comparing the cache at $u$ forces the write origins to
agree. With that write fixed, choose $X(i)=i$ and $Y(j)=u+j$.
The updated cache is the identity on positions. The top left of
the view reveals the read origin. The interval product lets each
axis vary while retaining an admitted value on the others.
This is the reasoning of \win{run_injective},
\win{Plan.guard_iff} and \win{Plan.specialize_iff}.
\end{proof}
These two choices of data need not agree. They also use an alphabet
growing with the input. Even \win{Plan.probe_iff}, which unifies
them by assigning distinct IDs to all original and patch cells at a
fixed start, requires many distinct labels. We next remove both
requirements.

\subsection{Using the library to validate a rewrite}\label{sec:windowclient}
The public module \lib{KVCache}{StableHLO.KVCache} defines
\code{adjusted}, the clamped offset for one axis. The module
\win{StableHLO.Window} applies that same definition to both forms of
the start expression. Its input type \code{Plan} keeps the three shapes
and four axes together. Each axis has two signed endpoints and a flag.
A \code{Policy} supplies just the flags, so a client can try a new
specialization without changing the domain of the theorem.

Listing~\ref{lst:window} describes the Repeated profile of
Table~\ref{tab:extra}. It has the shapes from the opening example.
The four lower and upper bounds are independent. All starts can be
zero, which witnesses nonemptiness. The write column starts at a
nonnegative index, so its sign test can be removed.
\begin{lstlisting}[float=htbp,caption={Removing the sign test on the write column (\texttt{WindowClient.lean})},label={lst:window}]
import StableHLO.Window
open StableHLO.Window

def repeated : Plan :=
  $\langle$$\langle$4, 5$\rangle$, $\langle$3, 3$\rangle$, $\langle$3, 2$\rangle$,
    $\langle$-4, 0, true$\rangle$, $\langle$0, 7, true$\rangle$, $\langle$-4, 4, true$\rangle$, $\langle$-6, 5, true$\rangle$$\rangle$

theorem fits : repeated.Fits := by
  unfold Plan.Fits Point.Fits
  decide

theorem live : repeated.Admits $\langle$0, 0, 0, 0$\rangle$ := by
  unfold Plan.Admits Axis.Admits
  decide

def keep : Policy := $\langle$true, false, true, true$\rangle$
example : repeated.minimum = keep := by decide

theorem safe : (repeated.specialize keep).Equivalent := by
  rw [Plan.specialize_iff fits live]
  unfold Policy.Subset
  decide
\end{lstlisting}
The first computation finds the minimum mask. The proof of \code{safe}
then certifies the candidate on all 4,320 tuples, for arbitrary element
types, by checking only a four-component inclusion. A different client
might have a recorded execution. The library's \win{Record.replay}
checks that observation against the model. Its \win{check} additionally
requires the arithmetic guard. This distinction will be important for
the repeated values in Section~\ref{sec:repeated}.

\section{One tuple and two observations}\label{sec:probe}
\subsection{A tuple independent of the policy}
For each axis choose
\begin{equation}\label{eq:corner}
    i_a^*=\max\{l_a,\min\{h_a,-1\}\}.
\end{equation}
Let $u,r$ be the two source origins at $i^*$ and $w,t$ the two
origins of an arbitrary specialization there. The following lemma
turns the universal choice of start into a single concrete one.

\begin{lemma}\label{lem:corner}
The tuple $i^*$ is admitted. For every policy $m$,
\[
     (u=w\ \land\ r=t)\quad\Longleftrightarrow\quad
     \mathcal E(p,m).
\]
Moreover each component of $t$ is either the corresponding component
of $r$ or zero.
\end{lemma}
\begin{proof}
Projection of $-1$ onto an interval belongs to that interval.
Whenever $B_a$ holds, $n\geq2$, $l_a\leq-1$, and
$-n<\min(h_a,-1)\leq-1$. Thus $i_a^*$ is in the disagreement
region. Failure to retain any required bit changes the corresponding
origin at $i^*$. On all other axes the clamp gives the same result.
Use Proposition~\ref{prop:policy}. Omitting an adjustment affects
only a negative argument, whose uncorrected clamp is zero.
\end{proof}
This last property of the replacement read is crucial. Our argument
allows the replacement \emph{write} to move to any legal origin.

\subsection{Choosing data by choosing the desired cache}
For any labeling $Z$ of the cache, and any symbol $e$, set
\begin{equation}\label{eq:data}
     X(i)=
     \begin{cases}e&i=u,\\ Z(i)&i\ne u,\end{cases}
      \qquad  Y(j)=Z(u+j).
\end{equation}
The source writes over $X(u)$, so its updated cache equals $Z$
everywhere. The observation of a pair of output planes $(A,B)$ is
\[
       \obs_u(A,B)=\big(A(u),B(\zz)\big).
\]
Both positions are in bounds because patch and view extents are
positive. If $w+[P]$ misses $u$, the target cache observation is
$e$. If it covers $u$, that observation is
\begin{equation}\label{eq:write}
      Y(u-w)=Z\big(u+(u-w)\big).
\end{equation}
Once the write is known to agree, the target view observation is
$Z(t)$. This order of reasoning lets us ignore the behavior of the
view under an incorrect write.

\begin{lemma}[Two tests on one labeling]\label{lem:label}
Assume $Z(u)\ne e$. Suppose
\begin{enumerate}
\item for every allowed $w$ covering $u$,
$Z(u)=Z(u+(u-w))$ implies $w=u$, and
\item for every allowed $t$, $Z(r)=Z(t)$ implies $r=t$.
\end{enumerate}
Then the observations of the two runs with data \eqref{eq:data}
agree if and only if $u=w$ and $r=t$.
\end{lemma}
\begin{proof}
Agreement at $u$ rules out the uncovered case. Apply the first
condition to \eqref{eq:write}. With a common write, agreement at
the first view position implies $r=t$ by the second. The reverse
implication follows from \eqref{eq:run}.
\end{proof}

\subsection{Resolving a possible conflict}
Use $\supp(i)=\{j\mid i_j\ne 0\}$, and write
\[
 S(u)=\{i\in[N]\mid \supp(i)=\supp(u)\},\qquad
 E(r)=\{i\in[N]\mid \forall j,\ i_j\in\{0,r_j\}\}.
\]
For any write covering $u$ the point $u+(u-w)$ belongs to $S(u)$.
Indeed its components lie between $u_j$ and $2u_j$ inclusive,
and it belongs to the source patch. A convenient sufficient
condition for the first part of Lemma~\ref{lem:label} is
\begin{equation}\label{eq:S}
        Z(i)=\flag_{\{i=u\}}\quad(i\in S(u)),\qquad e=0 .
\end{equation}
A sufficient condition for the second part, by Lemma~\ref{lem:corner},
is that $r$ be the only point of its color in $E(r)$.
The obvious choice of marking $r$ with a one may violate
\eqref{eq:S}. The polarity is free, however.

\begin{lemma}[One possible conflict]\label{lem:pivot}
The intersection $S(u)\cap E(r)$ is contained in the singleton
$\{\pi\}$ with
\[
 \pi_j=\begin{cases}0&u_j=0,\\ r_j&u_j\ne0.\end{cases}
\]
\end{lemma}
\begin{proof}
A shared point is zero in the first case. In the second case it
is nonzero and hence must equal $r_j$. If $r_j=0$ in this second
case, the intersection is empty.
\end{proof}

\begin{theorem}[Shared binary test]\label{thm:binary}
Define $c=\flag_{\{(\pi=r)\,\Leftrightarrow\,(\pi=u)\}}$ and
\begin{equation}\label{eq:bit}
 Z(i)=
 \begin{cases}
 c&i=r,\\
 1-c&i\in E(r)\setminus\{r\},\\
 \flag_{\{i=u\}}&i\notin E(r).
 \end{cases}
\end{equation}
Take $i^*$ from \eqref{eq:corner} and $(X,Y)$ from
\eqref{eq:data} with $e=0$. For every specialization $m$,
\begin{equation}\label{eq:result}
  \obs_u(\run(u,r;X,Y))=\obs_u(\run(w,t;X,Y))
    \quad\Longleftrightarrow\quad \mathcal E(p,m).
\end{equation}
This holds under any injective recoding of the two symbols.
\end{theorem}
\begin{proof}
On $S(u)$ outside $E(r)$ the required value is given by the last
line of \eqref{eq:bit}. At the only possible common point $\pi$,
the definition of $c$ gives $Z(\pi)=\flag_{\{\pi=u\}}$, whether or
not $\pi=r$. Therefore \eqref{eq:S} holds. A covered alternative
write returning the same value forces $u+(u-w)=u$, so $w=u$.
On $E(r)$ all points other than $r$ receive the opposite label.
Apply Lemmas~\ref{lem:label} and~\ref{lem:corner}. Finally, applying
a function to both input planes commutes with selecting any one
coordinate. An injective function reflects equality.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.75cm,y=.75cm,font=\small]
\foreach \dx/\lab in {0/{Constraints},5.4/{Source cache $Z$},10.8/{Inputs $X$ and $Y$}}{
\begin{scope}[shift={(\dx,0)}]
\node at (1,3.65) {\lab};
\draw[fill=ink!3,draw=none] (0,0) rectangle (2,3);
\end{scope}}
\fill[ocean!19] (0,0) rectangle (1,2);
\foreach \x/\y in {0/0,1/0,0/2,1/2}{
 \draw[rust,very thick,dashed] (\x+.07,\y+.07) rectangle (\x+.93,\y+.93);}
\foreach \dx in {0,5.4,10.8}{
 \begin{scope}[shift={(\dx,0)}]
 \draw[slate!80,step=0.75cm] (0,0) grid (2,3);
 \end{scope}}
\node at (.5,1.5) {$u$};
\node at (.5,.5) {$\pi$};
\node at (1.5,.5) {$r$};
\foreach \x/\y/\z in {0/0/0,1/0/1,0/1/1,1/1/0,0/2/0,1/2/0}{
 \node at (5.9+\x,.5+\y) {$\z$};}
\draw[ocean,thick] (5.4,0) rectangle (6.4,2);
\foreach \x/\y/\z in {0/0/0,1/0/1,0/1/0,1/1/0,0/2/0,1/2/0}{
 \node at (11.3+\x,.5+\y) {$\z$};}

\draw[ocean,thick,fill=ocean!10] (13.8,.5) rectangle (14.8,2.5);
\draw[ocean] (13.8,1.5)--(14.8,1.5);
\node at (14.3,2) {$1$};\node at (14.3,1) {$0$};
\draw[arr] (2.45,1.52)--(4.88,1.52);
\draw[arr] (7.95,1.52)--(10.25,1.52);
\node at (1,-.67) {\textcolor{ocean}{$S(u)$}, \textcolor{rust}{$E(r)$}};
\node at (6.4,-.67) {$c=1$};
\node at (11.8,-.67) {$X$};\node at (14.3,-.67) {$Y$};
\end{tikzpicture}
\caption{A nontrivial intersection. For $u=(1,0)$ and $r=(2,1)$,
the only shared point is $\pi=(2,0)$. It must be zero to distinguish
a write moved to $(0,0)$. Assigning one to $r$ gives the required
read test as well. Rows start at zero at the top.}
\label{fig:pivot}
\end{figure}

The formula uses no extra symbols when $u=r$ or when one axis is
saturated. For example, if $u=(1,0)$ and $r=(2,0)$, then $r\in
S(u)$ and $r\ne u$. Now $c=0$. Coloring both source corners with
one would let a write shifted to $(0,0)$ pass the cache test for a
patch of height two. Figure~\ref{fig:pivot} shows a configuration
where a third point fixes the polarity.

\subsection{Lean interface}
The proof in \code{anc/Probe.lean} uses \code{erase} for membership
in $E(r)$ and \code{support} for equality of supports. The crucial
lemma \code{only_pivot} is componentwise. Reconstructing $Z$ and
proving the implication from the two observations are factored into
\code{realizes} and \code{separates}. The latter is polymorphic in the
alphabet and will be reused below. The main statement has the form
\begin{lstlisting}
theorem complete {p : Plan} {s : Starts}
    (fits : p.Fits) (h : p.Admits s) (m : Policy) :
    matchAt (p.write (probe p))
      (p.reference (probe p) (x p) (y p))
      ((p.specialize m).deployed (probe p) (x p) (y p))
      $\leftrightarrow$ (p.specialize m).Equivalent
\end{lstlisting}
The parameter $s$ witnesses nonemptiness. It need not be the test
start. The separate theorems \code{admitted} and \code{positions}
show that the chosen tuple and both observations are legal.
\code{Probe.encoded} connects a recoded comparison directly to
inclusion of the minimum policy. In particular the two symbols may
be i32 values. The formulas take constant work per input cell. The
number of comparisons is independent of tensor size, although creating
the data and executing the graph still cost time proportional to the
arrays in a direct implementation.

\subsection{Replacing the arithmetic query with an observation}
Listing~\ref{lst:observation} imports the previous profile and the supplementary
module \code{Probe}. The functions \code{x} and \code{y} provide the
two Boolean inputs. The expressions defining them, and the start tuple
\code{probe repeated}, are shared across all candidate masks.
\begin{lstlisting}[float=htbp,caption={Testing the same rewrite with two cells (\texttt{ObservationClient.lean})},label={lst:observation}]
import WindowClient
import Probe
open StableHLO.Window Probe

def agrees (m : Policy) : Prop :=
  let s := probe repeated
  let a := x repeated
  let b := y repeated
  matchAt (repeated.write s) (repeated.reference s a b)
    ((repeated.specialize m).deployed s a b)

theorem decideByCells (m : Policy) :
    agrees m $\leftrightarrow$ (repeated.specialize m).Equivalent :=
  complete fits live m

example : agrees keep := (decideByCells keep).mpr safe

theorem catchRow : $\neg$ agrees $\langle$false, true, true, true$\rangle$ := by
  unfold agrees matchAt
  decide +kernel
\end{lstlisting}
The two examples illustrate how to use the equivalence. A
previously proved optimization predicts agreement on the probe. For
the faulty rewrite we evaluate the two cells directly in the kernel.
By \code{decideByCells}, this refutes equivalence. The tuple of zeros
in \code{live} is a legal start at which dropping any sign correction
would be invisible. Only its role as a witness of nonemptiness carries
over to the new proof.

The remaining supplementary modules make a different extension.
\code{Selectors} abstracts the two observed origins into a relation
on pairs of tags. It no longer needs a plan or even a notion of shape.
\code{Rectangles} specializes this criterion to bounded placements,
where the graph test can be replaced by four geometric checks. A
reader considering another pair of selectors can start at the abstract
criterion in Section~\ref{sec:rectangle}.

\section{Limits of the binary result}
The size of the alphabet is optimal for a nontrivial instance.
On a one-element alphabet every possible origin gives the same
answer. There is also a lower bound on the number of output ports
observed, even for arbitrarily large alphabets.

\begin{proposition}\label{prop:ports}
There is an admitted profile in the four-bit family on which
observing just one port, even in its entirety on every payload,
cannot distinguish all unsafe policies from the source.
\end{proposition}
\begin{proof}
Take a $4\times4$ cache, a $1\times1$ patch and a $1\times1$
view. Let the starts be fixed at $(-1,0,-1,1)$. Dropping the read
row correction gives the same cache for every input but reads row
zero instead of row three. Dropping just the write row correction
leaves the view unchanged for every input because the view reads
column one while the patch writes column zero. Both policies violate
\eqref{eq:need}. This is \code{Probe.needed_ports}.
\end{proof}

Now fix the source origins and permit the target to choose \emph{any}
legal write and read origins $w,t$, holding the rectangular operations
fixed. The read need no longer be in $E(r)$.

\begin{theorem}[Unrestricted alternative origins]\label{thm:three}
For a single test observed at the cache position $u$ and the first
view position, three symbols suffice to separate $(u,r)$ from every
other legal pair. In general two symbols do not suffice.
\end{theorem}
\begin{proof}
Use $e=0$ in \eqref{eq:data}, and set $Z(r)=2$, $Z(u)=1$ if
$u\ne r$, and all other entries to zero. Both source positions are
uniquely labeled, including the case $u=r$. Lemma~\ref{lem:label}
applies without the erasure hypothesis.

For the lower bound, take a single row of length five, patch length
three and view length one. Use source write $2$ and read $3$.
If the patch is $(a,b,c)$, the observed pair is $(a,b)$.
The following three alternative origins see only patch cells at
both observations.
\[
\begin{array}{c|ccc}
 (w,t)&(1,2)&(0,1)&(2,4)\\ \hline
 \obs_2 &(b,b)&(c,b)&(a,c)
\end{array}
\]
With at most two symbols at least one of $a=b$, $a=c$, $b=c$
holds. The corresponding alternative is indistinguishable regardless
of the original array. The upper and lower arguments are
\code{Probe.ternary} and \code{Probe.two_insufficient}.
\end{proof}
This lower bound fixes the observations in advance. It does not
apply to a protocol that inspects more positions or obtains several
different test images. Conversely, the upper bound concerns
alternative origins for a fixed call. The reduction to one call
over a full domain used the special sign policy in
Lemma~\ref{lem:corner}.

\section{Exactly when are three symbols necessary?}\label{sec:rectangle}
Fix a call with origins $(u,r)$. We continue observing the cache
at $u$ and the view at $\zz$. A \emph{competitor} is a different
pair of legal origins $(w,t)$. We first allow any subset of the
competitors, then specialize to all of them. This section concerns
one fixed call. No independence assumption on the raw starts is needed.

\subsection{A criterion for any two selectors}
Give each input position a distinct tag, with $X_i$ and $Y_j$ disjoint.
Let $F_w(i)$ be the tag selected by a write at $w$ and inspection at
$i$. The source observation has tags
\[
     a=F_u(u)=Y_{\zz},\qquad b=F_u(r).
\]
Form a directed graph on input tags by inserting an edge
$F_w(u)\to F_w(t)$ for each competitor. This retains the \emph{pairing}
of observations. The edge $a\to b$ is absent. Indeed $F_w(u)=a$
forces $w=u$, and for fixed $u$ the map $F_u$ is injective on
positions. Different cache positions always select different input tags.

\begin{lemma}[Two selectors]\label{lem:cut}
For any source tags $a,b$ and any edge relation, a binary labeling
distinguishes the source pair from all edges if and only if at least
one of the following holds.
\begin{enumerate}
\item There is no edge with both endpoints in $\{a,b\}$.
\item There is no directed path from $a$ to $b$, allowing length zero.
\end{enumerate}
\end{lemma}
\begin{proof}
If $a,b$ have the same label, an internal edge is fatal. In its
absence give the two tags one label and all other tags the other.
If $a,b$ have different labels, every edge out of the color of $a$
must end in that same color. Hence $b$ is unreachable. Conversely,
label precisely the vertices reachable from $a$ with one and put
zero elsewhere. No edge can have the color pair $(1,0)$.
\end{proof}

This is a special case of the implication graph method for Boolean
constraints~\cite{apt}. The declarations \code{TwoSelectors.possible}
and \code{TwoSelectors.window_iff} in \code{anc/Selectors.lean} prove
the criterion and its transfer to the actual \code{run} operation.
The graph in general may have long paths. For windows, allowing
\emph{every} legal pair simplifies the obstruction dramatically.

\subsection{Four displacements suffice}
Use componentwise inequalities and let $H=N-V$ be the last legal
read origin. Write $P_w=w+[P]$ and put
\[
  \Delta=\{(1,0),(0,1),(2,0),(0,2)\}.
\]
For a nonzero displacement $d$, consider the following conditions.
\begin{align}
 &d\leq u,\quad d\in[P],\quad u+d\leq H,\quad u+d\ne r,
             \label{eq:move}\\
 &r\in P_u\quad\text{or}\quad r\notin P_{u-d}.
             \label{eq:out}
\end{align}
Thus $u-d$ is a legal earlier write which still covers $u$. The
forward displacement $u+d$ supplies a different legal read.

\begin{theorem}[Four checks]\label{thm:short}
A single binary test fails to exist against all legal competitors
if and only if $r\ne u$ and some $d\in\Delta$ satisfies
\eqref{eq:move}--\eqref{eq:out}. In that case there are three
competitors witnessing impossibility.
\end{theorem}
\begin{proof}
Suppose the conditions hold. The graph has the loop and path in
Figure~\ref{fig:triangle}. The loop rules out equal labels at $a,b$.
To get the last edge when $r\in P_u$, shift both the write and the
read back by $d$, preserving the patch offset of $r$. Otherwise
the read stays at $r$ and still selects $X_r$ by~\eqref{eq:out}.
Lemma~\ref{lem:cut} rules out binary labels.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
    tag/.style={circle,draw=ink,fill=ink!4,minimum size=8.5mm,inner sep=2pt}]
\node[tag] (a) at (0,0) {$a$};
\node[tag,draw=ocean,fill=ocean!7] (d) at (4,0) {$Y_d$};
\node[tag] (b) at (8,0) {$b$};
\draw[arr] (a) to[out=135,in=225,looseness=5] node[left] {$(u,u)$} (a);
\draw[arr] (a) -- node[above=2pt] {$(u,u+d)$} (d);
\draw[arr] (d) -- node[above=2pt] {$(u-d,t)$} (b);
\end{tikzpicture}
\caption{The obstruction. Edge labels are competing write and read
origins. On the last edge take $t=r-d$ for $r\in P_u$ and $t=r$
otherwise. For the length-five example the displacement is two
columns. The loop shown here can replace the loop at $b$ in the
earlier proof.}
\label{fig:triangle}
\end{figure}

Conversely, if $a=b$ there is no internal edge, so assume $a\ne b$,
equivalently $r\ne u$. Failure of binary labeling implies a path
from $a$ to $b$. Take a shortest one. Its length is at least two.
Every interior vertex is some $Y_k$ with $0\ne k\in[P]$ and $k\leq u$.
Indeed an outgoing edge must start at $X_u$ or such a patch tag
or $a$. Reaching $X_u$ is impossible since any edge into $X_u$
would itself start at $X_u$. Repeating $a$ would contradict minimality.

If $r\in P_u$, the first edge leaves $a$ and hence uses write $u$.
Its head $Y_k$ gives $u+k\leq H$ and $u+k\ne r$. We may shorten $k$
to a positive unit vector in its support unless that gives $r$.
If two axes are available, at most one unit step can give $r$.
If only one is available and the unit step gives $r$, then $k$ took
at least two steps on that axis. Use two.

Suppose instead that $b=X_r$. Use the \emph{last} interior vertex
$Y_k$. The write on the last edge must be $u-k$, and it misses $r$.
We need only a unit step, but $u+k$ itself might exceed $H$.
The following invariant resolves the difficulty. The first edge
gives $u\leq H$. Every reachable patch displacement vanishes
on axes where $u_j=H_j$.
Indeed the initial displacement vanishes, and an edge from $Y_i$
to $Y_{i'}$ uses write $u-i$ and read $u-i+i'\leq H$.
In particular every unit step along the support of $k$ is legal.
If $k$ uses just one axis, a unit step on that axis still misses $r$.
Otherwise $r$ would lie in a patch shifted by one but outside the
original patch, so it would be one below $u$ on that axis and would
also lie in the patch shifted by $k$. If $k$ uses both axes, choose
a unit step leaving unchanged an axis on which $r$ is outside $P_u$.
The chosen step $d$ satisfies~\eqref{eq:out}. Also $u+d\ne r$
because $u+d\in P_u$. This proves necessity.
\end{proof}

The Lean proof in \code{anc/Rectangles.lean} avoids a shortest-path
construction. It inducts over reachability for the invariant
(\code{Box.active}), uses the first and last edges separately
(\code{Box.path_bad}), and checks the reduction to the four small
displacements (\code{Box.short}). The final theorem is
\code{TwoSelectors.Box.four_checks}. It admits independent upper
corners for the write and read domains. For actual windows take
$N-P$ and $N-V$. The test for existence costs a constant number
of coordinate comparisons.

\begin{corollary}[Irredundancy]\label{cor:irredundant}
No proper subset of $\Delta$ suffices in Theorem~\ref{thm:short}.
\end{corollary}
\begin{proof}
Use a one-cell view on a line. In the inactive dimension all extents
are one and both origins are zero. Write $(N,P,u,r)$ for the active
coordinates. With $(4,2,1,3)$ the unit step works and the double
step exceeds $u$. With $(5,3,2,3)$ the unit step lands on $r$,
so it fails~\eqref{eq:move}. The double step works since $r$ lies
in the original patch and $u+2=4$ is a legal read. Either axis
can be active. Thus each of the four displacements can be the sole
witness. The Lean theorem \code{Box.irredundant} checks the four
boxes and derives impossibility of binary separation for each.
\end{proof}

\subsection{Generating a test without the graph}
The criterion by itself leaves a practical problem. The graph can
have as many edges before deduplication as there are pairs of legal
origins. A label obtained by graph traversal is expensive to compute
for a single cell. We can dispense with traversal altogether.

\begin{corollary}[Direct labels]\label{cor:direct}
Suppose a binary test exists against all competitors. Mark $Y_{\zz}$
with one. If $r=u$, set all remaining bits to zero. Otherwise set
$X_i=\flag\{i\notin\{u,r\}\}$ and, for $k\ne\zz$, set
\[
Y_k=\begin{cases}
\flag\{u+k\leq H,\ u+k\ne r\}&r\in P_u,\\
\flag\{u\leq H,\ k_j=0\text{ whenever }u_j=H_j\}&r\notin P_u.
\end{cases}
\]
These arrays separate the source pair. Each label requires a bounded
number of coordinate operations, independently of all extents.
\end{corollary}
\begin{proof}
When $r=u$ only the source returns two ones. In every other case
the source returns $(1,0)$. For a competitor to return one in the
first position it must cover $u$ since $X_u=0$. Its write is
$w=u-k$ for some $k\leq u$ in $[P]$ with $Y_k=1$.

If $r\in P_u$, any nonzero such $k$ satisfies
\eqref{eq:move}--\eqref{eq:out}, hence gives the obstruction by the
shortening argument above. So $w=u$. Every legal read other than
$r$ then selects a one.

If $r\notin P_u$, a read $t$ hitting the shifted patch gives offset
$i=t-w$. When $k=\zz$ this means $u\leq t\leq H$. When $k\ne\zz$
the label at $k$ already requires $u\leq H$. In both cases
$u_j=H_j$ forces $k_j=0$ and then $i_j=0$, so $Y_i=1$.
A read missing the shifted patch can select zero only at $r$, since
$u$ is covered. To be a competitor we would need $k\ne\zz$.
The unit-step argument for $X_r$ in Theorem~\ref{thm:short} now
applies to $k$, again giving the obstruction.
\end{proof}
The function \code{Box.label} implements the rule. The theorem
\code{Box.optimal} states that the resulting pair works if and only
if some binary pair works. Materializing both arrays takes linear
time in their combined size for fixed-width coordinates.

\section{Experiments}\label{sec:experiment}
\subsection{Protocol}
We lowered the source and the transposed targets with JAX and
jaxlib 0.8.2 on CPU, using Python 3.13 and NumPy 2.3.5. The exposed
StableHLO version was 1.13.5. The start arguments remained runtime
i32 scalars. All targets were constructed explicitly by choosing
which signed corrections to retain. The library's template recognizer
had to recover the mask from the emitted IR. For each profile we
used the \emph{same} binary arrays and starts for all sixteen masks.
We compiled the serialized modules for XLA CPU and independently
evaluated them in the StableHLO interpreter. The driver checked their
full binary outputs against each other. To make the decision it read
only the two scalar locations in Theorem~\ref{thm:binary} from each
output pair.

The driver also generated Lean propositions checking the extents,
interval membership, start tuple, effective source origins, both
binary arrays and the sequence of measured scalar observations for
the source and all targets. We reduced these checks with
\code{decide +kernel}, compiled with \code{--trust=0} and replayed
the modules with \code{leanchecker}. The results must agree with an
independent calculation of \eqref{eq:need}. All 21 profiles passed
these checks. This links the experiment to the mathematical arrays.
Faithfulness of the recognizer, the compiler and extraction of
measurements remains a separate matter.

\subsection{Profile selection}
The first sixteen profiles share $N=(4,5)$, $P=(2,3)$ and $V=(3,2)$.
For each subset of the four axes, use $[-n,0]$ on those axes and
$[0,n]$ elsewhere, with $n$ the corresponding cache dimension.
This realizes all sixteen minimum policies. The grid was deliberately
chosen so that every endpoint has identical
corrected and uncorrected clamp results. The other five cases are
listed in Table~\ref{tab:extra}. The full i32 profile admits
$2^{128}$ start tuples. In that case calculating the test requires
four projections of $-1$, independent of the size of the domain.

\begin{table}[t]
\centering
\caption{Five additional profiles. Shapes are rows by columns.
Single numbers in the last two rows denote singleton intervals.
The first row uses the full signed 32-bit interval on every axis.}
\label{tab:extra}
\small
\setlength\tabcolsep{5pt}
\begin{tabular}{@{}lcccl@{}}
\toprule
Profile & $N$ & $P$ & $V$ & Intervals in write, read order\\
\midrule
Full & $4\times5$ & $2\times3$ & $3\times2$ & $[-2^{31},2^{31}-1]^4$\\
Repeated & $4\times5$ & $3\times3$ & $3\times2$ &
 $[-4,0],[0,7],[-4,4],[-6,5]$\\
Saturated & $5\times3$ & $5\times2$ & $1\times2$ &
 $[-6,5],[0,8],[-9,-5],[0,5]$\\
Coincident & $4\times4$ & $2\times2$ & $2\times2$ &
 $-1,-1,-1,-1$\\
Overlap & $3\times2$ & $2\times1$ & $1\times1$ &
 $-1,0,-1,-1$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{What do simpler tests miss?}
We compared with three controls. The first inspects the \emph{origins}
at all combinations of lower and upper endpoints using the clamp
formula. At each such tuple this detects any distinguishable change
of data movement, independent of a particular payload.
The other two controls use the critical tuple but replace
\eqref{eq:bit} with a label one only at $u$ or only at $r$.
Both use \eqref{eq:data} and the same pair of output cells.
We ran those two input controls on XLA CPU. They do not form
part of the kernel observation check for the binary construction.

\begin{table}[t]
\centering
\caption{Decisions over all 16 masks per profile. Columns to the
right of the rules count invalid pairs detected. Endpoints compares
all corner origins. The next two columns mark just one position in
the desired cache. Last are the two individual cells of the proposed
test and their union.}\label{tab:res}
\small
\setlength\tabcolsep{5pt}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
 & & & &\multicolumn{2}{c}{Mark only}&\multicolumn{3}{c}{Proposed}\\
\cmidrule(lr){5-6}\cmidrule(lr){7-9}
Profile & Valid & Invalid & Endpoints & $u$ & $r$ & Cache & View & Both\\
\midrule
Subsets &81&175&0&132&145&112&122&175\\
Full &1&15&0&12&13&12&10&15\\
Repeated &2&14&0&10&12&8&10&14\\
Saturated &16&0&0&0&0&0&0&0\\
Coincident &1&15&15&15&15&12&12&15\\
Overlap &2&14&14&8&12&8&10&14\\
\midrule
All &103&233&29&177&197&152&164&233\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:res} shows why the polarity choice matters.
Labeling the write corner alone loses 56 detections. Labeling the
read corner alone loses 36. No valid policy was rejected by the
binary test. For the subset family the 81 valid pairs admit a direct
check. Independently on each axis, three of the four choices of
necessity and retention are valid, giving $3^4$ pairs.
The experiment is a designed coverage test. Its counts do not
estimate the proportion of faulty rewrites in production.

\subsection{A repeated payload and two clean controls}\label{sec:repeated}
For the profile labeled Repeated, the library supplies
\[
 X=\begin{pmatrix}
 3&9&11&-9&30\\
 1&2&0&0&0\\
 5&7&-7&9&5\\
 8&0&11&-9&30
 \end{pmatrix},\qquad
 Y=\begin{pmatrix}11&-9&30\\11&-9&30\\11&-9&30\end{pmatrix}.
\]
At the start in Figure~\ref{fig:shift}, omitting the write row
adjustment preserves every output word. The first view cell now reads
$Y(1,1)$ in place of $Y(0,1)$. The two values are equal, as are
the two exposed original boundary rows in columns two through four.
A unique-ID rerun exposes 18 differing positions.
This example uses the library's original measurement start.
Equation~\eqref{eq:corner} chooses $(-1,0,-1,-1)$ for the new test.

We replayed the library's complete CPU sweep on the Repeated grid.
Of $5\cdot8\cdot9\cdot12=4320$ tuples, 2,592 give different
origins for that omission. The data above conceal 1,944 of them.
Keeping the write row test and both read tests, while removing only
the write column test, yields agreement on all 4,320. All sixteen
policies work on Saturated. Its full-height write and always-clamped
read row explain why even negative arguments require no correction.

The same suite checks 374 boundary cases against CPU, interpreter and
NumPy, and verifies rejection of twelve syntactically valid IR
mutations by the template recognizer. In a separate full-range
control all sixteen policies agree at $(1,1,1,1)$ on measured words
and IDs. Fifteen are unsafe. The checker returned distinguishing
starts and cells which reproduced on both execution paths. This
last control illustrates the limitation of a complete label set
at an arbitrary sample.

\subsection{Unrestricted origins on small arrays}
The arbitrary-origin experiment uses a different population.
For each $N$ in Table~\ref{tab:rect} take every positive $P,V$ fitting
in $N$, every legal source pair and all other legal pairs as competitors.
For a cache of height $h$ and width $w$ the number of instances is
$\bigl(\binom{h+1}{2}\binom{w+1}{2}\bigr)^2$, by choosing the start
and end of the write and read intervals on both axes. Only the case
$P=V=N$ has no competitor.

\begin{table}[tb]
\centering
\caption{Minimum alphabet for all legal competitors. Binary cases
are divided according to whether equal labels on $a,b$ work.
The last column counts ternary cases missed by trying only unit
displacements.}\label{tab:rect}
\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
& & &\multicolumn{2}{c}{Two symbols} & &\\
\cmidrule(lr){4-5}
Cache & Calls & One & Equal possible & Distinct needed & Three & Step two\\
\midrule
$1\times5$&225&1&89&117&18&1\\
$1\times9$&2,025&1&614&837&573&55\\
$2\times3$&324&1&145&170&8&0\\
$3\times3$&1,296&1&530&677&88&0\\
$3\times4$&3,600&1&1,384&1,770&445&0\\
$4\times4$&10,000&1&3,674&4,504&1,821&0\\
$5\times5$&50,625&1&17,549&18,534&14,541&82\\
\midrule
All &68,095&7&23,985&26,609&17,494&138\\
\bottomrule
\end{tabular}
\end{table}

The driver \code{anc/rectangles.py} compares the graph test,
enumeration of all displacements and the four checks. They agreed
on all $68\,095$ instances with $10\,196\,496$ competitors in total.
We generated the arrays of Corollary~\ref{cor:direct} for the
$50\,601$ calls admitting a binary solution and the ternary arrays
of Theorem~\ref{thm:three} for the rest. Direct array writes and
reads separated all $6\,864\,164$ and $3\,332\,332$ respective
competitors.

For the first four sizes the driver independently executed the
literal assignments to the rectangular array for all binary inputs.
Bit $j$ of a Python integer holds a cell for assignment $j$, so that
bitwise operations evaluate a full truth table at once. Of
$64\,345\,536$ pairs of an instance and an assignment, $4\,535\,598$
distinguished all competitors. In every instance the existence of a
separating assignment agreed with the criterion. These are finite
checks on the selection semantics. They do not use XLA or measure
the frequency of a fault in deployed code.

\section{Beyond single-coordinate selection}

\paragraph{Arithmetic shape profiles.}
In another library example a matrix of shape $[b,Ck]$ is reshaped to
$[b,k,C]$ before a broadcast bias and a prefix slice. The batch and
width axes follow arithmetic grids $b_i=b_0+i\delta_b$,
$w_j=w_0+j\delta_w$ with nonnegative steps, $0\leq i\leq a$,
$0\leq j\leq d$. The theorem \lib{Profile}{Request.iff_probes}
reduces the export conditions and layout check to three shapes
\[
       (b_0,w_0),\quad(b_0,w_{\min(1,d)}),\quad(b_a,w_d).
\]
Endpoints bound the monotone inequalities. Divisibility of the
first two widths by $C$ gives divisibility of the step when it
exists. For $C=4$, admitting every width from 8 to 20 passes the
endpoint checks but fails at 9. For bias width $B\in\{1,C\}$,
\lib{Profile}{Request.same_reads} establishes
\[
  \big((q(w/C)+j)C+k,\ \text{if }B=1\text{ then }0\text{ else }k\big)
     =(qw+jC+k,\ k\bmod B)
\]
at each legal output coordinate $(q,j,k)$. We observed 16 exact CPU
outputs, 102 guard failures and 14 refused IR mutations. Here the
small test set follows from divisibility and monotonicity.

\paragraph{Layouts and arithmetic.}
A layout path selects one bounded index. Of 192 generated path
pairs (seed 20261228), the checker found 142 equivalent and 50
different pairs. The interpreter replayed all 50 distinguishing
inputs. In contrast, a \texttt{dot\_general} output depends on an
ordered family of operand pairs. The theorem \lib{Dot}{evaluate_congr}
transfers equality of these families through a \emph{common} evaluator.
In 24 multi-axis dot comparisons (seed 573), eight preserved order,
eight changed the measured result and eight reordered both contracting
axes together while preserving the measured integer answer. Those last
eight fail the stronger order check. Comparing different rounding
orders requires reasoning beyond the selection law~\eqref{eq:run}.

\section{Related work}
\paragraph{Translation validation and complete tests.}
Pnueli, Siegel and Singerman~\cite{tv} developed the approach of
checking a translation instance. Alive2~\cite{alive} gives bounded
translation validation for LLVM. Our instance is a recognized pair
of templates and a domain of starts, with a proof for every start in
that domain. The dependence of a complete test on an explicit fault
class is familiar from conformance testing, including Chow's work on
finite-state designs~\cite{chow}. Here the alternatives are stateless
rectangular updates and reads. The two-cell construction exploits
the geometry of the allowed origin changes. Generating one pattern
to detect several faults is also a goal of test compaction, for
example in the SAT-based method of Eggersgl\"u\ss{}
et al.~\cite{atpg}. Once two input tags are distinguished, forcing
their binary labels reduces to elementary implications~\cite{apt}.
Here rectangular access guarantees that an obstruction for the full
family has a path of length two and one of four displacement witnesses.

\paragraph{Tensor programs.}
TensorRight~\cite{tensorright} proves rewrite rules for broad classes
of tensor shapes and ranks. Tenspiler~\cite{tenspiler} uses verified
lifting into a tensor language. Bang et al.~\cite{mlirtv} encode
translation validation for MLIR in SMT with abstraction of arithmetic
and reductions. Tucker et al.~\cite{practical} combine concrete and
symbolic interpretation for MLIR. Our fixed-rank result takes
advantage of a stronger restriction than those general approaches.
The element computations are selections, and the only freedom in
the emitted targets is retention of sign corrections.

The closest indexing comparison is CIVIC~\cite{civic}. It represents
expected and generated indexing behavior by independently constructed
contracts and uses Presburger reasoning about bounds, coverage,
uniqueness and correspondence. Its examples include nested dynamic
slices in XLA. The problem of equal shapes concealing different
origins is therefore well established. Our result supplies a concrete
binary input with a proof that two observations suffice for a
specific family, together with the failure of that alphabet bound
for unrestricted origins. This is a different question from
discovering indexing bugs in compiler implementations.

\paragraph{Lean developments.}
Bhat et al.~\cite{ssa} verify peephole rewrites in an extensible
SSA setting. SHerLOC~\cite{sherloc} analyzes StableHLO in Lean,
including translation to typed syntax and reporting problematic
constructs. TorchLean~\cite{torchlean} develops neural network
semantics and verification in Lean. LePallas~\cite{lepallas}
covers safety and equivalence of TPU kernels using a common Lean
value model for translated programs. We focus on a complete test for one lowering,
using interval independence and visibility of both outputs.

\section{Reproducibility and trust}
We used \href{\githome/lean-stablehlo/tree/bb7537cd7a202622318a24384e9e1bae26f6a6e4}{\texttt{lean-stablehlo}
revision \texttt{bb7537cd7}} and Lean 4.35.0.
From the paper directory, \code{python3 -S anc/clients.py ROOT}
builds the imports in \code{ROOT/lean-stablehlo} and checks the two
complete examples. The source archive also contains the three proof
modules. Their main theorems depend
only on the standard Lean principles of propositional extensionality,
classical choice and quotient soundness or a subset thereof. In a
Python 3.13 environment, set \code{A} to the absolute path of the
extracted \code{anc} directory and run from that checkout
\begin{lstlisting}
python -m pip install -r requirements-mlir.txt
lake build
T=$\$$(mktemp -d)
export LEAN_PATH="$\$$T:$\$$(lake env printenv LEAN_PATH)"
for M in Probe Selectors Rectangles
do
  lean --root="$\$$A" --trust=0 -DwarningAsError=true \
    -o "$\$$T/$\$$M.olean" "$\$$A/$\$$M.lean"
done
leanchecker Probe Selectors Rectangles
\end{lstlisting}
The remaining commands compare both experiments with the archived
reports and replay the four upstream controls. The array enumeration
can also run on its own with any recent Python interpreter.
\needspace{9\baselineskip}
\begin{lstlisting}
python "$\$$A/binary.py" . > measured.json
diff "$\$$A/binary.json" measured.json
python -S "$\$$A/rectangles.py" > counts.json
diff "$\$$A/rectangles.json" counts.json
for f in window_differential profile_differential differential dot_differential
do python "tests/$\$$f.py"
done
\end{lstlisting}
The file \code{binary.json} lists the four intervals, starts, both source origins,
minimum policy and observation pairs. The source pair comes first
and is followed by masks in lexicographic order with false before
true. No sample is required to run the universal proof.

The upstream recording format bounds each input matrix to 64 cells,
requires positive extents and signed i32 starts, and checks the
printed graphs against a restricted syntax. The mathematical result
uses arbitrary finite positive extents. For machine deployment the
extents and indices must fit the indicated signed types. The IR
reader, integrity of execution records, and the correspondence
between the handwritten model and StableHLO remain outside the
kernel proof. A deployment that silently accepts starts outside
the promised intervals loses the guarantee. A correlated domain
may even exclude $i^*$, invalidating the necessity argument.
A recognizer refusal supplies no evidence of semantic inequivalence.

\section{Conclusion}
The construction works because the source update can realize
any desired image of the cache. Write alternatives constrain that
image on a set of fixed support. Read alternatives constrain it
on a set containing at most one point of each support. A single
choice of polarity reconciles them. This explains both the sufficiency
of two symbols for the sign policies and the need for a third
on certain unrestricted calls. For those calls the smaller alphabet
fails for a concrete reason. Three competing placements impose
inconsistent constraints on two observed colors. The four checks
locate this obstruction without enumerating all placements. In its
absence a single formula supplies the input bits in any order.

\section*{Acknowledgment}
A generative AI tool (AI) drafted the manuscript and assisted with
the literature review, supplementary Lean proofs, experiments and
typesetting.

\end{document}